\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Counterexamples to Woodall's Tightness Conjecture\\for Cyclic Orders}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Woodall asked whether a collection of cyclic orders is tight whenever every four-order restriction is pseudo-tight. We give five orders on six letters for which every four-order restriction is tight but the entire collection is not even pseudo-tight. The ten shortest-path supports are uniquely determined and the five orders have a simultaneous straight-line realization. A four-order example on seven letters shows that the conjecture also fails for an odd number of letters. For a second system on six letters the sum of the individual pair minima is \(15\), while the simultaneous minima are \(16\) for good topological drawings and \(19\) for straight-line drawings. These are results with prescribed rotations, not counterexamples to Zarankiewicz's crossing-number formula. An appendix records a seven-letter, five-order extension obtained during independent verification.
\end{abstract}

\section{Definitions}
A cyclic order is a word modulo cyclic shifts. Its reversal is denoted by a bar. The cyclic-order graph has an edge for swapping any adjacent pair, including the wraparound pair; that unordered pair labels the edge. A walk's support is the set of labels that occur. Call the specified centre orders \(R_a\), and the auxiliary leaf orders \(T_i\). For each centre pair \(ab\) let \(P_{ab}\) be a shortest path from \(R_a\) to \(\overline R_b\). Tightness requires paths \(Q_{ij}\) from \(T_i\) to \(\overline T_j\) such that \(ij\) occurs in \(P_{ab}\) exactly when \(ab\) occurs in \(Q_{ij}\). In pseudo-tightness, \(ab\) is required if \(ij\) occurs in every shortest \(P_{ab}\), and forbidden if it occurs in none. Our positive certificates use simple paths; negative tests allow arbitrary walks, a weaker condition. These are Woodall's definitions \cite{woodall}. The conjecture in the discussion after Theorem 6(c) is distinct from Theorem 6(c) itself, whose hypothesis is odd \(n\).

\section{Five orders on six letters}
\begin{theorem}
The orders \(012345,021543,053124,012453,052341\) form a collection whose four-centre restrictions are all tight, yet it is not pseudo-tight. The orders are simultaneously realizable by straight segments.
\end{theorem}
For the centre pairs in lexicographic order, the following words attain the shortest distances:
\begin{verbatim}
01: 01 02          02: 45 04 12       03: 45 12 02 01
04: 34 24 23       12: 34 35 04       13: 34 35 02 01
14: 15 02 05       23: 24 14 12 35    24: 24 13 34 05
34: 35 24 23
\end{verbatim}
Indeed, each word reaches the required reversal. Its labels make a graph with at most four edges and maximum degree two. The parity graphs of two walks between the same endpoints differ by a cut: on each triple the sum of the three swap parities equals the change of cyclic orientation, and a graph \(D\) even on every triple satisfies \(D_{ij}=D_{0i}+D_{0j}\pmod2\). The three possible sizes of the smaller side of a nontrivial cut yield respectively five, eight, or nine cut edges. At most two, four, or four of these are in the displayed graph. Thus toggling cannot reduce its size. Equality for a nontrivial cut occurs only for two nonadjacent degree-two vertices, here only in row \(13\). The resulting support \(04,05,13,23\) has no eligible first move at \(021543\). Since length is at least parity-graph size, equality forces no repeated labels and the displayed support is unique in each row.

For four retained centres, relabel them increasingly and enumerate the leaf rotations
\[
0123,\quad0132,\quad0213,\quad0231,\quad0312,\quad0321
\]
by \(0,\ldots,5\). Write \(A,\ldots,F\) for the lexicographic centre pairs. The six digits encode \(T_0,\ldots,T_5\); the next fifteen words are the \(Q\)'s in lexicographic leaf-pair order. A dash is the empty walk.
\begin{verbatim}
omit  rotations   words
0     140305      B BC - A EC D E D C F FED - EBA FABD -
1     144302      B B - A E DAB E D - CF EFDC - EC FD AB
2     223441      DAB EBDA - - E B - - E FC FC - DC DF B
3     014532      A AE - DB FE B F - E C CF - DCF D B
4     000535      AEC AEC - DB - FBC - F - - F - DE DEF BC
\end{verbatim}
These are checked by applying each adjacent swap, checking the endpoint against the reversal, and comparing supports with the transposed centre table. The accompanying script checks all 75 words.

For global pseudo-tightness, the only allowed supports at leaf pairs \(04,45,34\) are respectively \(\{02,12\},\{02,03\},\{04,12,13,24\}\). Every walk may be based at \(T_4\), by reversing direction and all cyclic orders if needed. The first support forces \(0,1,2\) to occupy consecutive positions: the other positions are fixed throughout, and a connected label set cannot move labels between separate intervals. The second support similarly forces \(0,2,3\) consecutive. Cutting at \(4\), up to reversal the possible orders are \(10234\) and \(12034\). In the first no move of the third support is allowed. In the second the reachable states are \(12034,21034,41032\); only labels \(12,24\) are used there. Thus even a walk cannot have the required third support.

For straight-line realization, put the leaves at
\[
(-5,9),\,(-9,6),\,(-10,2),\,(-4,1),\,(9,11),\,(1,-5)
\]
and the centres at \((10,12),(-13,-6),(2,-7),(-3,-14),(-14,3)\). Counterclockwise determinant comparisons give the stated orders; small generic perturbations preserve them.

\section{Four orders on seven letters}
\begin{theorem}
The orders \(0123456,0145362,0564231,0632154\) are pseudo-tight but not tight. Thus the conjecture fails also with seven leaves.
\end{theorem}
Use the same four-centre notation as above. The pseudo-tight certificate is
\begin{verbatim}
0144000    A D D DC DC FA FD FD ED ED A EB D D EA D D D FA DC FBC
\end{verbatim}
Here and below the finite searches are specified explicitly and the exact implementations are supplied. For each centre pair, breadth-first search on the \(6!=720\) rotations determines distances; on an edge increasing distance by one, propagate every support augmented by the edge label. At the goal this gives all shortest supports, since every shortest walk has strictly increasing distance from its start and every propagated walk has the computed minimum length. The six distances and support multiplicities are
\[
(5,2,4,6,4,5),\qquad (2,1,1,5,1,1).
\]
Check the positive words against the union and intersection of these support sets and the required endpoints. For the negative check take all ten products of the six support choices. For each leaf pair, delete every complementary label in the four-centre cyclic-order graph. For a given pair of leaf orders, existence of an exact-support walk is equivalent to the target reversal lying in the start component and every required label occurring within that component. Necessity is immediate; sufficiency follows by traversing a representative edge of every required label, joining these traversals by paths inside the component. Assign the leaf orders in sequence over their six possibilities, rejecting a branch as soon as a pair fails this test. Each of the ten products leaves no assignment. The certificate scripts reproduce this result. For four centres the only four-centre restriction is the entire collection; hence this example contradicts the odd-leaf version without any interpretation of the even-leaf example. The rotation system is simultaneously realized by the centres \((93,86),(77,85),(2,34),(20,86)\) and the leaves \((19,72),(10,45),(75,76),(59,67),(13,37),(4,19),(15,1)\).

\section{Pairwise and simultaneous crossing minima}
A good drawing has no crossing between adjacent edges, at most one transverse crossing per independent edge pair, and no triple crossings or edge--vertex incidences except endpoints. For a pair of centres, the two-edge paths through individual leaves give a cyclic-order path with one swap at each crossing: this is Woodall's Theorem 5 \cite{woodall}. Two such two-edge paths cannot cross twice: smoothing at one of two alternating crossings of the resulting four-cycle would give two simple closed curves with one transverse intersection. Exchanging centres and leaves gives precisely the transposed support on the other side. Thus the sum of the pair distances is a lower bound, and equality implies tightness.

The five-centre example has pair-distance sum \(33\), and its good drawings have at least \(34\) crossings. The pair minima here are also attained by segments. Cut each cyclic order to a linear order. Use two centres on a horizontal line and rays into the upper half-plane, the left fan pointed right and the right fan pointed left. Place each leaf at its same-label intersection of rays. Exactly the leaf pairs occurring in the same order in both cut orders yield crossings. The verified cuts, as left cyclic shifts, are \((0,3),(1,5),(0,3),(0,1),(1,5),(0,3),(0,3),(0,1),(0,2),(0,1)\) in the centre-table order. For the odd four-centre example the good-drawing lower bound is \(28\): the pair distances sum to \(26\), equality is impossible, and cut parity is even on seven letters.

\begin{theorem}
For the four orders \(012345,014532,054231,032154\) on six leaves, the pair-distance sum is \(15\), the good topological minimum is \(16\), and the straight-line minimum is \(19\).
\end{theorem}
The six centre pairs in lexicographic order have respectively the supports of the swap words
\begin{verbatim}
45 01     23     05 04     02 12 03 13     23 14 15     13 12 45
\end{verbatim}
The fourth pair alone has additional shortest supports, of \(14\,15\,04\,05\) and \(35\,25\,34\,24\). The finite shortest-path test and exact-support component test above verify that all three choices fail tightness. A pseudo-tight witness is
\begin{verbatim}
014400    A D D DC DC FD FD ED ED EB D D D D FA
\end{verbatim}
For a good topological drawing, use the following planarization. Number original edges \(6p+i+1\), directed from centre \(p\) to leaf \(i\). The rows give successive crossings along those edges, omitting none; parentheses isolate edges.
\begin{verbatim}
(10)       ()         (12)       ()          (13)      (14 11)
()         (19 10)    (16 15 20) (18 17 21 22) (11)    ()
()         ()         (23)       (24 12)     (15 17 25) (16 18)
(13 14 19) (21 20 23 24) (22)   ()          ()         (25)
\end{verbatim}
Take the six leaf rotations \(0312,0123,0213,0213,0321,0321\). The pairs determining rotations \((e,f,-e,-f)\) at crossings \(10,\ldots,25\) are
\begin{verbatim}
(1,8) (6,-11) (3,16) (5,19) (6,19) (9,-17) (9,-18) (10,-17)
(10,-18) (8,-19) (9,20) (10,20) (10,21) (15,20) (16,20) (17,-24)
\end{verbatim}
The cyclic-dart successor composed with edge reversal has 16 three-cycles and 16 four-cycles. The ribbon graph caps to a connected oriented surface with Euler characteristic \(26-56+32=2\), hence to a sphere. Joining opposite darts at crossings gives a good drawing: the crossing table has no adjacent edge pairs or repeated pairs. This proves the upper bound of \(16\).

For the segment upper bound the centres \((0,3)\), \((9,4)\), \((18,0)\), \((11,11)\) and the leaves \((10,9)\), \((10,16)\), \((15,1)\), \((9,2)\), \((8,6)\), \((7,7)\) give \(19\) by direct orientation tests. For the lower bound, retain only necessary orientation conditions. At a centre, include the six opposite rays along with the leaf rays. The half-circle starting at leaf \(0\) contains five positions after \(0\): choosing which positions contain actual rays (\(2^5\) ways) fixes all twelve labels from the prescribed cyclic order and antipodality. Placing the other centre in one of twelve gaps fixes the signs \(d_i=[pqi]\); the other centre must allow \(-d\). Here \([ijk]\) denotes the sign of the determinant of the three homogeneous planar points. Write \(S_{ij}=[pij]\), \(T_{ij}=[qij]\). The affine dependence of \(p,q,i,j\) has sign vector \((T_{ij},-S_{ij},d_j,-d_i)\) up to common sign. Its entries cannot all carry the same sign, and a crossing occurs exactly when the two sign classes each contain a centre and a leaf, i.e. \(S_{ij}=T_{ij}\) and \(d_i=d_j\).

Any cyclic triple with \(S_{ij}=S_{jk}=S_{ki}\) fixes \([ijk]\) to that sign by the area sum; likewise for \(T\). The three signs \(d_o[ouv],-S_{ou}T_{ov},S_{ov}T_{ou}\) cannot all agree by the two-dimensional determinant identity at \(o\). Record the forced signs and reject conflicts across pairs. Process centre pairs in order \(01,02,12,03,13,23\), using the sum of assigned costs plus per-pair minima for unassigned pairs to discard totals exceeding \(18\). The minima in this order are \(2,1,4,2,3,3\), and remaining branch counts are \(561,2880,3050,5732,880,0\). Every segment drawing would supply these necessary signs, so no such drawing has at most \(18\) crossings. Genericity may be obtained by a small perturbation preserving all strict crossing and rotation data.

\clearpage\appendix
\section{Odd five-centre certificate added during verification}
For the rotations \(0612345,0261543,0531624,0162453,0523461\), every four-centre restriction is tight but the full system is not pseudo-tight. Use the same BFS and component tests, and take the index in the generated support list in \texttt{check\_woodall\_odd.js}, indexed from zero. For each deleted centre the six indices and seven leaf orders are
\begin{verbatim}
omit  support indices  leaf rotations
0     000000           1502054
1     000010           1543024
2     000000           2234412
3     000001           0145321
4     000000           0105350
\end{verbatim}
For every leaf pair the script enumerates simple paths using just the transposed support and checks one has the exact required support. For global pseudo-tightness construct the required and permitted labels by intersection and union for every centre pair. In each permitted-label graph the target reversal must be in the starting component, and every required label must occur in the component. Exhaustive assignment over the 24 five-centre orders gives no solution. This impossibility even permits arbitrary walks. A straight realization uses the centres and leaves \((A,B)\) below, with leaf \(6\) placed at \(B_1+(1,-20)/1000\):
\begin{align*}
A &=((-10,50),(4,-46),(152,-162),(80,13),(-80,-96)),\\
B &=((10,-32),(0,36),(19,11),(-27,-38),(-18,6),(1,-24)).
\end{align*}
The integer-scaled orientation test in the script verifies all orders; generic perturbations preserve them.

\noindent AI tools used: ChatGPT
\end{document}